\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1.01in,vmargin=.82in]{geometry}
\usepackage{pict2e,xcolor,booktabs,array}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=5pt]{caption}
\definecolor{waveink}{HTML}{234B5B}
\definecolor{wavesoft}{HTML}{B6C7CD}
\definecolor{waveline}{HTML}{3C6171}
\usepackage[hidelinks]{hyperref}
\pdftrailerid{}
\hypersetup{pdftitle={Signed hidden coefficients from a single-port wave response},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\dv}{\,dV_g}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\jj}{\mathcal J}
\allowdisplaybreaks[1]
\title{Signed hidden coefficients from a single-port wave response}
\author{Mark Gladden - Astra models\\[3pt]{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can one scalar source and receiver distinguish an increase in a cubic wave coefficient in one region from a decrease in another? On a known closed manifold we take the coefficient to be a known positive smooth multiple of the port profile plus a signed combination of known nonnegative templates. Their minimum distances from the port are positive and distinct. The limiting diagonal seventh response to temporal exponentials separates all amplitude vectors and all tangent directions on any open interval of positive rates. A template at depth $\delta$ has linear sensitivity at the reference with logarithmic decay exponent $6\delta$. If a term in a comparison also visits a second hidden vertex, its absolute value has a strictly faster exponential upper bound. Thus the first depth at which the amplitudes differ cannot be cancelled. On each compact amplitude box, finitely many rates at a common sufficiently long finite horizon give a Lipschitz inverse for exact seventh-derivative data. This does not count physical experiments or guarantee a usable noise threshold.
\end{abstract}

\section{The problem and the data}

Suppose two known regions are hidden from a wave source. The cubic coefficient increases in the nearer region and decreases in the farther one. A comparison principle for ordered coefficients does not apply. Nor can we focus the source on one region at a time: its spatial shape is fixed. We ask whether changing only the temporal rate can separate such changes. At seventh order the observed scalar is already cubic in the coefficient, so contributions from the two regions do not simply add.

Let $(M,g)$ be a known smooth connected closed Riemannian manifold of dimension $d=2$ or $3$. The known operator $A=-\Delta_g+V$ has smooth real potential and strictly positive lowest eigenvalue. Let $b$ be a fixed real smooth nonzero nonnegative function. For a scalar input $f$ we observe
\begin{equation}\label{eq:wave}
  q_{tt}+Aq+a q^3=b f(t),\qquad q(0)=q_t(0)=0,\qquad
  Y_a(f)(t)=\langle b,q(t)\rangle_{L^2(M)} .
\end{equation}
Only $f$ varies between observations. Write $K=\supp b$ and $\rho(x)=\dist_g(x,K)$. The complete known reference is $a_0=c b$, where $c\in C^\infty(M)$ is strictly positive. Let $\chi_1,\ldots,\chi_N$ be known nonzero smooth nonnegative real functions with
\begin{equation}\label{eq:dictionary}
 0<\delta_1<\cdots<\delta_N,\qquad
 \delta_j=\dist_g(\supp\chi_j,K),\qquad
 a_\theta=a_0+\sum_{j=1}^N\theta_j\chi_j,\quad \theta\in\R^N .
\end{equation}
The supports may overlap. A change of sign in one template is not allowed, but the unknown amplitudes have no sign restriction. Neither simple spectrum nor cyclicity of $b$ is assumed.

For $L,\sigma>0$, let $f_{\sigma,L}(t)=e^{\sigma(t-L)}$ on $[0,L]$ and define the diagonal Taylor coefficient
\begin{equation}\label{eq:finite}
 J_{\sigma,L}(\theta)=\frac{1}{7!}D^7Y_{a_\theta}(0)
 [f_{\sigma,L},\ldots,f_{\sigma,L}](L),\qquad
 J_\sigma(\theta)=\lim_{L\to\infty}J_{\sigma,L}(\theta).
\end{equation}
The limit in this definition is justified below. No third- or fifth-order response is measured.
\begin{theorem}\label{thm:main}
Under \eqref{eq:wave}--\eqref{eq:dictionary}, on every nonempty open interval $I\subset(0,\infty)$ the map $\theta\mapsto(J_\sigma(\theta))_{\sigma\in I}$ is injective. Its differential has trivial kernel at every $\theta\in\R^N$.

For each compact box $B\subset\R^N$ there are rates $\sigma_1,\ldots,\sigma_m\in I$, a horizon $L_0<\infty$, and a constant $c_B>0$ such that, for every fixed $L\ge L_0$,
\begin{equation}\label{eq:stable}
 \left(\sum_{\ell=1}^m|J_{\sigma_\ell,L}(\theta)-J_{\sigma_\ell,L}(\eta)|^2\right)^{1/2}
 \ge c_B\|\theta-\eta\|_2 \qquad(\theta,\eta\in B).
\end{equation}
\end{theorem}
The inverse in \eqref{eq:stable} is defined on the measured image of $B$. The samples count exact directional derivatives, not finite-amplitude recordings. The proof does not construct an optimal list of rates. It identifies a part of the seventh response that is linear in a hidden change and cannot be cancelled by the remaining nonlinear terms. Compactness then gives finitely many measurements.

\paragraph{Relation to earlier results.}
At this same port, Gladden \cite[Thm.~2 and \S5]{gladden} separates arbitrary smooth, pointwise ordered pairs given equality of their seventh response derivatives for all temporal directions and all finite horizons. Appendix~D, (D1) of \cite{gladden} already gives both terms of \eqref{eq:scalar}, including their coefficients, as a limit of finite-horizon diagonal probes. The ordered comparison uses the zero-rate limit. The introduction and \S7 of \cite{gladden} also mention finite-dimensional companion studies and the need for dictionary assumptions. Here the class is smaller but the comparison pair need not be ordered.

Kawashita and Kawashita use exponential wave indicators to read distance \cite{kawa}. Their mixed-media theorem \cite[Thm.~1.2]{mixed} distinguishes the nearer of two groups with opposite indicator signs when their minimum travel distances differ. Its indicator pairs the returning field, after background subtraction, with the emission profile. In Kuan's semilinear elliptic problem \cite[Lem.~3.5, (3.16), Thm.~4.2]{kuan}, the auxiliary indicator weights the contrast by $|v_f|^{2m}$, hence by six factors in the cubic case. That indicator is linear in the contrast and uses spatially chosen boundary traces; the convex-hull theorem assumes a one-sign jump.

Depth ordering also underlies layer stripping for the one-dimensional Helmholtz reflection map, including multiple reflections \cite{wine}. For a one-dimensional Schr\"odinger operator, exponential agreement of two scalar Weyl functions at high energy detects agreement of the potentials on an initial interval \cite{simon,gesz}. Those equations are linear in the field; neither observable is a seventh amplitude derivative. In nonlinear acoustics, Kaltenbacher and Rundell \cite{west} prove linearized injectivity for a Westervelt coefficient from time traces; Kaltenbacher \cite{jmgt} proves local identifiability in a different acoustic equation with a designed excitation. S\'a Barreto and Stefanov \cite{phase} recover a cubic coefficient from transmitted phase shifts using different incident directions. A scalar test of the semilinear wave response in \cite{lassas} still permits spatially variable boundary inputs, as Tzou's point-receiver geometry theorem \cite[Thm.~1.1]{tzou} permits spatially variable nearby sources.

The distinction in Theorem~\ref{thm:main} is that, for the known port and templates in \eqref{eq:dictionary}, the first changed amplitude survives even the terms that visit a second hidden vertex. This gives separation of pairs and tangent directions using the diagonal seventh response alone. The subsequent passage to finitely many measurements belongs to the compact finite-dimensional stability principle studied by Alberti and Santacesaria \cite[\S2]{alberti}.

\section{The cubic functional of the coefficient}

Fix $\sigma>0$. Write $R_k=(A+k^2\sigma^2)^{-1}$, $u=R_1b$, $v=R_7b$ and
\[
 w=R_3(au^3),\qquad w_5=R_5(au^2w).
\]
It is useful to distinguish the functional of a coefficient from its parameterization:
\begin{equation}\label{eq:scalar}
 \jj_\sigma(a)=-9\int_M vau^2w_5\dv-3\int_M vau w^2\dv,\qquad
 J_\sigma(\theta)=\jj_\sigma(a_\theta).
\end{equation}
The first integral nests the three multiplications by $a$ in a chain. In the second, two separate inner multiplications feed the outer one. We call this the fork. Figure~\ref{fig:trees} shows how the two trees acquire different distance costs.

For clarity we derive (\ref{eq:scalar}) with its finite cutoff. Put $S(r)=A^{-1/2}\sin(r\sqrt A)$ and $(\mathcal IF)(t)=\int_0^tS(r)F(t-r)\,dr$. On any fixed interval the first seven variations exist: in an $H^s$ algebra, $s>d/2$, $S(r)$ is uniformly bounded in the equivalent $A$-graph norm. Thus $q=\mathcal I(bf)-\mathcal I(aq^3)$ has a unique small solution by contraction in $C([0,L];H^s)$ for small $\|f\|_1$. Analytic dependence near zero follows from the implicit function theorem there, with identity derivative in $q$ at zero. Large-data existence is not needed. The possibly nonzero Taylor coefficients through order seven are
\begin{align*}
 q_1&=\mathcal I(bf), &q_3&=-\mathcal I(aq_1^3),\\
 q_5&=-3\mathcal I(aq_1^2q_3),&
 q_7&=-3\mathcal I\big(a(q_1^2q_5+q_1q_3^2)\big).
\end{align*}
The three coefficient slots make $J_{\sigma,L}$ a polynomial of degree at most three in $\theta$. Internally computed $q_3,q_5$ are not supplied lower-order data.

Expand each term of $q_7(L)$ into iterated delay integrals. A propagator delay $r\ge0$ upstream of $k$ forcing leaves contributes $S(r)e^{-k\sigma r}$, since that delay shifts each of those leaves back by $r$. A finite initial time imposes the indicator that each path from the terminal observation to a forcing time has total delay at most $L$. The norm of the integrand is bounded by a constant times the product of the $e^{-k\sigma r}$: the tree is finite, products in $H^s$ are continuous and all $k\ge1$. Dominated convergence removes the indicator. Integrating each delay then replaces its propagator by $R_k$, by the scalar Laplace transform of $S$. Moving the last resolvent to $b$ by self-adjointness gives \eqref{eq:scalar}, including both negative signs. This limit concerns coefficients of solutions, not convergence of the undamped nonlinear wave to an equilibrium.

\section{Distance estimates for the resolvents}

Write $G_{k,\sigma}(x,y)$ for the positive kernel of $R_k$ and $d(x,y)$ for geodesic distance. We need a bound which can be integrated through coincident nonlinear vertices, where a pointwise bound on the kernel itself can fail.

\begin{lemma}\label{lem:green}
For fixed $k>0$, the limit $-\sigma^{-1}\log G_{k,\sigma}(x,y)\to k d(x,y)$ holds uniformly on compact sets away from the diagonal. For every $0<\alpha<1$ and large $\sigma$,
\begin{equation}\label{eq:weighted}
 \sup_x\int_M e^{\alpha k\sigma d(x,y)}G_{k,\sigma}(x,y)\,dV_g(y)
 \le C_{\alpha,k}\sigma^{-2}.
\end{equation}
\end{lemma}

\begin{proof}
Use $G_{k,\sigma}=\int_0^\infty e^{-k^2\sigma^2 t} p^V(t,x,y)\,dt$. A bounded real potential gives $e^{-\|V\|_\infty t}p^0\le p^V\le e^{\|V\|_\infty t}p^0$. In particular it is strictly positive. The short-time logarithmic asymptotic $4t\log p^0\to-d^2$ is uniform on compact sets, and the upper bound
\[
 p^0(t,x,y)\le C_\varepsilon t^{-d/2}
   e^{-d(x,y)^2/(4(1+\varepsilon)t)},\qquad 0<t\le1,
\]
holds for each $\varepsilon>0$ on the closed smooth manifold; see Norris \cite[Thms.~1.1, 2.1]{norris}. The saddle for $k^2\sigma^2t+d(x,y)^2/(4t)$ occurs at $t=d(x,y)/(2k\sigma)$ with value $k\sigma d(x,y)$. For the lower bound on $G$ integrate on an interval of fixed small relative width about this $t$, using the logarithmic heat lower estimate. For the upper bound retain a small fraction of each of $k^2\sigma^2t$ and $d(x,y)^2/t$ to integrate the prefactor; the rest of the exponent is bounded below by its minimum. Letting the width and exponent losses tend to zero proves the stated limit uniformly for distances bounded away from zero. The portion $t\ge1$ decays like $e^{-c\sigma^2}$, for a positive constant $c$.

For \eqref{eq:weighted}, reserve a fraction $\gamma>0$ of the Gaussian exponent to integrate in space. Completing the square in $d(x,y)$ in the remainder bounds
\[
 \alpha k\sigma d(x,y)-
 \frac{(1-\gamma)d(x,y)^2}{4(1+\varepsilon)t}
 \le \frac{\alpha^2(1+\varepsilon)}{1-\gamma}k^2\sigma^2 t.
\]
Choose $\varepsilon,\gamma$ so that the coefficient on the right is less than one. Compact smooth geometry gives $\sup_x\int_M e^{-c d(x,y)^2/t}\,dV_g(y)\le C t^{d/2}$ for $0<t\le1$. The remaining time integral is $O(\sigma^{-2})$. For $t\ge1$ the weight is at most $e^{\alpha k\sigma\operatorname{diam}M}$ and is absorbed by the time decay.
\end{proof}

As a consequence,
\begin{equation}\label{eq:external}
 u(x)\le C\sigma^{-2}e^{-\alpha\sigma\rho(x)},\qquad
 v(x)\le C\sigma^{-2}e^{-7\alpha\sigma\rho(x)}.
\end{equation}
We will also use a local lower estimate. If $F_\sigma\ge0$ and $F_\sigma\ge c_1\sigma^{-m}$ on a fixed ball $U$, then $R_k F_\sigma\ge c_2\sigma^{-m-2}$ on any strictly smaller concentric ball. Indeed, for $x$ there and $t\in[\sigma^{-2},2\sigma^{-2}]$, the heat mass of $U$ is bounded below independently of $x$ and $\sigma$. This follows by applying the short-time semigroup to a smooth cutoff supported in $U$ and equal to one on the smaller ball. Integrating over this time interval gives the estimate. No positive minimum for $b$ on the boundary of $K$ is required.

\section{An extra hidden interaction has a strict cost}

Denote the three coefficient locations by $x,y,z$. In the chain let $x$ be the innermost and $z$ the terminal vertex. In the fork let $x,y$ be the inner vertices. Write $X=\rho(x)$, $Y=\rho(y)$, $Z=\rho(z)$ and $d_{xy}=d(x,y)$. Figure~\ref{fig:trees} labels the factors at each vertex and the resolvent on each edge.

\begin{figure}[htb]
\centering
\begingroup\setlength{\unitlength}{1pt}\begin{picture}(425,109)
\put(100,99){\makebox(0,0){\sffamily\bfseries\footnotesize A. Chain}}
\put(323,99){\makebox(0,0){\sffamily\bfseries\footnotesize B. Fork}}
{\color{wavesoft}\linethickness{0.45pt}\Line(211,9)(211,99)}
{\color{waveink}\linethickness{0.8pt}\Line(24,54)(104,54)}
{\color{waveink}\linethickness{0.8pt}\Line(104,54)(183,54)}
{\color{waveink}\linethickness{0.8pt}\Line(249,77)(385,54)}
{\color{waveink}\linethickness{0.8pt}\Line(249,30)(385,54)}
\put(24,54){\color{waveink}\circle*{19}}
\put(24,54){\makebox(0,0){\color{white}\small\ensuremath{x}}}
\put(104,54){\color{waveink}\circle*{19}}
\put(104,54){\makebox(0,0){\color{white}\small\ensuremath{y}}}
\put(183,54){\color{waveink}\circle*{19}}
\put(183,54){\makebox(0,0){\color{white}\small\ensuremath{z}}}
\put(249,77){\color{waveink}\circle*{19}}
\put(249,77){\makebox(0,0){\color{white}\small\ensuremath{x}}}
\put(249,30){\color{waveink}\circle*{19}}
\put(249,30){\makebox(0,0){\color{white}\small\ensuremath{y}}}
\put(385,54){\color{waveink}\circle*{19}}
\put(385,54){\makebox(0,0){\color{white}\small\ensuremath{z}}}
\put(24,31){\makebox(0,0){\small\ensuremath{u^3}}}
\put(104,31){\makebox(0,0){\small\ensuremath{u^2}}}
\put(183,31){\makebox(0,0){\small\ensuremath{u^2 v}}}
\put(277,81){\makebox(0,0){\small\ensuremath{u^3}}}
\put(277,23){\makebox(0,0){\small\ensuremath{u^3}}}
\put(385,31){\makebox(0,0){\small\ensuremath{uv}}}
\put(64,66){\makebox(0,0){\color{waveink}\footnotesize\ensuremath{R_3}}}
\put(144,66){\makebox(0,0){\color{waveink}\footnotesize\ensuremath{R_5}}}
\put(324,74){\makebox(0,0){\color{waveink}\footnotesize\ensuremath{R_3}}}
\put(324,35){\makebox(0,0){\color{waveink}\footnotesize\ensuremath{R_3}}}
\end{picture}\endgroup
\caption{The two terms of the seventh response. Each dot carries one factor of $a$ as well as the indicated external factor. Read each edge from left to right. The index in $R_k$ is its distance weight. At the terminal vertex $z$, $v=R_7b$ contributes seven units in addition to the powers of $u=R_1b$. The diagrams give the integrations in \eqref{eq:scalar}, not locations on $M$.}
\label{fig:trees}
\end{figure}

\noindent Inserting the kernels in \eqref{eq:scalar} gives the two length expressions
\begin{align}
 C&=3X+3d_{xy}+2Y+5d_{yz}+9Z,\label{eq:costc}\\
 F&=3X+3d_{xz}+3Y+3d_{yz}+8Z.\label{eq:costf}
\end{align}
For instance, the chain has terminal depth weight $2+7=9$ and the fork has $1+7=8$. If the supports of the three multipliers force $C$ or $F$ to be at least $D$, the corresponding absolute integral is bounded by $C_\alpha e^{-\alpha\sigma D}$ for $\sigma\ge1$ sufficiently large. To see this, use \eqref{eq:external} on external factors and write each internal kernel as its weighted version from \eqref{eq:weighted} times $e^{-\alpha k\sigma d}$. Integrate the resulting weighted kernels starting from leaves, and integrate the last vertex over the finite volume. The constant may depend on the three multiplier norms. The two internal integrations do not require excluding any diagonal.

\begin{lemma}\label{lem:tree}
A designated hidden vertex at distance at least $\delta_*$ from $K$ forces either length to be at least $6\delta_*$. If a different vertex is also hidden at distance at least $\delta_1$, with $\delta_*\ge\delta_1$, the length is at least $6\delta_*+4\delta_1$.
\end{lemma}
\begin{proof}
Since $\rho$ is 1-Lipschitz, replace each edge by either signed difference of its endpoint depths. In \eqref{eq:costc} the choices $(X-Y,Y-Z)$, $(Y-X,Y-Z)$, $(Y-X,Z-Y)$ give, respectively,
\[
 C\ge 6X+4Y+4Z,\qquad C\ge10Y+4Z,\qquad C\ge14Z.
\]
In \eqref{eq:costf}, choosing $(X-Z,Y-Z)$, $(X-Z,Z-Y)$, $(Z-X,Y-Z)$, $(Z-X,Z-Y)$ gives
\[
 F\ge6X+6Y+2Z,\quad F\ge6X+8Z,\quad
 F\ge6Y+8Z,\quad F\ge14Z .
\]
For a designated $x$ in the chain the first bound charges four units of depth to either additional vertex. If the designated vertex is $y$ or $z$, its own bound is already at least $10\delta_*$. For a designated inner fork vertex use the first fork bound when the other inner vertex is hidden, and the corresponding $8Z$ bound when $z$ is hidden. A designated outer fork vertex costs at least $14\delta_*$. These alternatives prove both assertions, even if two integrations visit the same template or the same location.
\end{proof}

At $a_0$ all the kernels and coefficient factors in the two integrals are nonnegative before their overall minus signs. Define $k_j(\sigma)=-D\jj_\sigma(a_0)[\chi_j]$. Differentiating the cubic inserts $\chi_j$ in each of the three slots of each tree, with two equivalent inner placements in the fork.
\begin{proposition}\label{prop:baseline}
For every $j$, $k_j(\sigma)>0$ and
\begin{equation}\label{eq:logk}
 \lim_{\sigma\to\infty} -\frac{1}{\sigma}\log k_j(\sigma)=6\delta_j .
\end{equation}
\end{proposition}
\begin{proof}
Lemma~\ref{lem:tree} and the integrated kernel upper estimate show that $k_j\le C_\alpha e^{-6\alpha\sigma\delta_j}$. For the reverse logarithmic bound it suffices to keep the chain with $\chi_j$ at the innermost vertex. By self-adjointness its positive contribution is
\[
 9\int_M\chi_j u^3 R_3(a_0 u^2 t)\dv,\qquad t=R_5(a_0vu^2).
\]
Fix $\varepsilon>0$. Choose closed balls $H\subset\{\chi_j>0\}$ and $U\subset\{b>0\}$ of positive radii so that every distance between them is $<\delta_j+\varepsilon$. This uses the closures of the positivity sets, not a positive boundary trace. On $U$, $a_0=cb$ is bounded below. The local estimate after \eqref{eq:external}, on successive smaller visible balls, gives polynomial lower bounds for $u,v,t$ and thus $a_0u^2t$ on a ball $U'\Subset U$. Restrict the integrals for both $u=R_1b$ and $R_3(a_0 u^2t)$ to $U'$. The off-diagonal lower estimate in Lemma~\ref{lem:green} gives, throughout $H$ for large $\sigma$, lower bounds with exponential rates at most $\delta_j+2\varepsilon$ and $3(\delta_j+2\varepsilon)$, respectively, up to polynomial factors. Integration over $H$ shows that the limsup in \eqref{eq:logk} is at most $6(\delta_j+2\varepsilon)$. Positivity holds at every positive rate by strict positivity of each resolvent kernel and the positive volumes of the balls. Sending $\varepsilon\downarrow0$ and $\alpha\uparrow1$ proves the claim. The balls remain fixed until the limit in $\sigma$ has been taken.
\end{proof}

\section{Distinguishing secants and tangent directions}

Write $H_\theta=a_\theta-a_0$. In either tree insert $a_0+H_\theta$ in each of its three slots. Terms with no and with one hidden multiplier give $J_\sigma(0)$ and $-\sum_j\theta_jk_j(\sigma)$, respectively. Consider the difference of the remaining terms at $\theta$ and $\eta$. Per term, subtract the products by replacing the differing slots one at a time. Each difference has a slot $H_\theta-H_\eta$ and a \emph{different} slot which is $H_\theta$ or $H_\eta$. Both may have either sign, and their supports may intersect.

If $j_*$ denotes the first index where $\theta$ and $\eta$ differ, the changed slot is supported in $\{\rho\ge\delta_*\}$ with $\delta_*=\delta_{j_*}$. The other hidden slot is supported in $\{\rho\ge\delta_1\}$. Lemma~\ref{lem:tree} consequently gives the comparison
\begin{equation}\label{eq:comparison}
 J_\sigma(\theta)-J_\sigma(\eta)
 =-\sum_{j\ge j_*}(\theta_j-\eta_j)k_j(\sigma)
 +O_{\alpha,\theta,\eta}\!\left(e^{-\alpha\sigma(6\delta_*+4\delta_1)}\right).
\end{equation}
Choose $\alpha<1$ close enough to one that $\alpha(6\delta_*+4\delta_1)>6\delta_*$. Table~\ref{tab:scales} shows which terms survive the normalization.

\begin{table}[htb]
\centering\small
\caption{Terms in \eqref{eq:comparison} after division by $k_{j_*}(\sigma)$. Only the first changed amplitude survives as $\sigma\to\infty$. The last row uses an upper bound on the error, not an exact exponent.}
\label{tab:scales}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Source of the term} & \textbf{Reason for its scale} & \textbf{Limit} \\
\midrule
First changed template & Reference sensitivity $k_{j_*}$ & $-(\theta_{j_*}-\eta_{j_*})$ \\
Each later template $j$ & $6\delta_j>6\delta_*$ & $0$ \\
Additional hidden vertex & $\alpha(6\delta_*+4\delta_1)>6\delta_*$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent Divide \eqref{eq:comparison} by $k_{j_*}(\sigma)$. Proposition~\ref{prop:baseline} makes the error tend to zero and also gives $k_j/k_{j_*}\to0$ for $j>j_*$. Thus the normalized difference tends to $-(\theta_{j_*}-\eta_{j_*})$. This proves separation on the full positive-rate axis without a smallness assumption on the amplitudes.

The derivative in a direction $h\ne0$ has the same decomposition, now with $H_h$ in the changed slot. Terms other than the derivative of the linear part have an additional $H_\theta$ in a different slot. With $j_*$ the first nonzero coordinate of $h$, the derivative divided by $k_{j_*}(\sigma)$ therefore tends to $-h_{j_*}$. In particular the differential is injective even at parameters where the sensitivity at an individual rate has no fixed~sign. Each $J_\sigma$ and each directional derivative is real analytic in $\sigma>0$, by local norm-convergent resolvent expansion in the $H^s$ graph norm and multiplication in the Sobolev algebra. The identity theorem now gives both separations on any nonempty open positive-rate interval, proving the first part of Theorem~\ref{thm:main}.

\section{A fixed finite sampling scheme on each box}

We give the short compactness argument because a full-rank Jacobian at each parameter would not by itself rule out distant points with identical data. For a fixed compact box $B$, consider triples
\[
 (\theta,v,t)\in B\times\mathbb S^{N-1}\times[0,\operatorname{diam}B],
 \qquad \theta+tv\in B .
\]
This is a compact set. The continuous quantity
\[
 Q(\theta,v,t;\sigma)=\int_0^1 D_\theta J_\sigma(\theta+utv)[v]\,du
\]
equals the normalized secant for $t>0$ and the directional derivative at $t=0$. For every triple it is nonzero at some $\sigma\in I$, by the two separation statements just proved. The sets where an individual evaluation is nonzero are open in the triple space. A finite subcover gives $\sigma_1,\ldots,\sigma_m$ in $I$. The maximum of the absolute values at these rates has a positive minimum $c_*$ there. This supplies a lower Lipschitz bound for the vector of limiting rate values on $B$.

It remains to choose one finite horizon. For any one of these finitely many rates, $J_{\sigma,L}$ and $J_\sigma$ belong to the finite-dimensional space of polynomials of degree at most three in $\theta$. The convergence in \eqref{eq:finite} at a fixed unisolvent set of points gives convergence of their coefficients by interpolation. For example one can use the tensor grid $\{0,1,2,3\}^N$ and the space of degree at most three in each coordinate. This coefficient convergence is uniform on $B$ for both values and first derivatives. Choose $L_0$ so the sampled finite-horizon Jacobian differs from the limiting Jacobian by at most $c_*/2$ in operator norm throughout $B$ for $L\ge L_0$. Integrating the difference along a segment in the box bounds the error in its secant by $\frac12c_*\|\theta-\eta\|_2$. This proves \eqref{eq:stable}. Bounded derivatives on the compact box give the upper Lipschitz bound as well.

If smooth inputs compactly supported in $(0,L)$ are required, first fix $L$ and then approximate each exponential in $L^1(0,L)$. Continuity of the seven-linear response follows from the finite Duhamel recursion. Interpolation at the same finite grid therefore controls the change of values and first derivatives on $B$ and preserves a positive secant bound for sufficiently good approximations. All approximations use the same spatial port. At a single $\theta$, the span of the rows $D_\theta J_\sigma(\theta)$ for $\sigma\in I$ is already all of $\R^N$, since its annihilator is zero. One may select $N$ independent rows there. This local rank fact does not bound the number of rates needed uniformly in \eqref{eq:stable}.

\section{What the theorem does not distinguish}

\paragraph{Lower order and signal size.}
If the collocated third derivative were separately measured, its limiting diagonal Taylor coefficient (the derivative divided by $3!$) would be $-\int_M a (R_1b)^3 R_3b\dv$. It is linear in $a$. The same positive-ball lower and weighted upper estimates give exponent $6\delta_j$ for its template sensitivities, so distinct exponents give linearly independent sensitivity functions. Evaluations at $N$ suitable rates of that limiting third-order map then suffice by elementary linear algebra. This is a different datum. The seventh-order result requires the gap in Lemma~\ref{lem:tree} because its functional is cubic, not linear. We do not assert that seventh order is necessary or preferable. Exponentially small high-rate signals are useful for the proof but need not be useful for quantitative measurements. The estimate supplies no numerical lower bound on $c_B$ for a prescribed sampling scheme. A change supported at distance $\delta$ cannot reach a collocated measurement before time $2\delta$: finite propagation first brings the forcing there and only then can a difference source send a wave back.

\paragraph{Transverse directions and equal depths.}
A reduced third-order receiver does not justify recovering arbitrary hidden profiles. For a direct obstruction, take $M=(\R/\mathbb Z)^2$, $A=1-\partial_x^2-\partial_y^2$, a smooth nonzero port $b=b(x)\ge0$ whose support is a proper subset of the $x$-circle, and $a_0=b$. For this control only, replace the receiver by the fixed test profile $d_0=a_0^2 b^5$ and consider its third response. This is not a measurement in Theorem~\ref{thm:main}. For any $h$ supported away from $K$, $(a_0+h)^2b^5=a_0^2b^5=d_0$: the perturbation vanishes everywhere $b$ is nonzero. The third-response difference in any directions $f_1,f_2,f_3$ at time $T$ is
\[
 -6\int_0^T\!\int_M h\,u_{f_1}(t)u_{f_2}(t)u_{f_3}(t)
          [S(T-t)d_0]\dv\,dt,\qquad u_f=\mathcal I(bf).
\]
All factors except $h$ are independent of $y$. Thus every $h(x,y)=\chi(x)\cos(2\pi n y)$ with $\chi$ hidden and $n\ge1$ is invisible to this reduced datum. This is not a claim that all such $h$ have the same full seventh response as zero. For $n=1$, translation by half a period does give identical \emph{full} responses for the two opposite perturbations $a_0\pm h$, by conjugacy of \eqref{eq:wave}. These are not two different vectors in a dictionary satisfying \eqref{eq:dictionary}. Nor does an equality of two template depths settle identifiability by itself. It removes the strict ordering of the linear exponents; a rank-based argument in that setting would have to verify sensitivity rank for the specified profiles. No equal-depth recovery theorem or reconstruction of unknown profiles, locations or geometry is asserted here.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}